\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={An Appell function on a K3 surface and the leading error in the square of an elliptic period},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[An Appell function on a K3 surface]{An Appell function on a K3 surface and the leading error in the square of an elliptic period}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
On the line where the two arguments are negatives of each other, a quartic hypergeometric series represents the normalised holomorphic period of a family of K3 surfaces. A rational substitution transforms it into the square of Legendre's complete elliptic integral of the first kind. For the truncated series we prove that the error divided by $p$ has simple zeros after reduction at every regular supersingular parameter. We compute the derivative at these zeros and determine the poles of the reduced error. The pole order at infinity drops by one precisely when $2^{p-1}\equiv1\bmod p^2$. These results concern a holomorphic period. Computing the full physical integral also requires a pairing of periods and a choice of cycles.
\end{abstract}
\maketitle
\section{From two variables to one}
In the work of Duhr and Maggio \cite{dm} and of Alim and La Mantia \cite{alm} on the two-loop conformal integral known as the \emph{traintrack}, the holomorphic form leads in a suitable chart to the Appell function
\begin{align*}
 \Pi(x,y)&=F_2(1/2;1/2,1/2;1,1;x,y)\\
 &=\frac1{\pi^2}\int_0^1\!\int_0^1
 \frac{du\,dv}{\sqrt{u(1-u)v(1-v)(1-xu-yv)}} .
\end{align*}
We take the positive branch at the origin. For $y=-x$ and $|x|<1$, the expansion of the last factor converges uniformly on the real unit square, even beyond the domain $|x|+|y|<1$ of the double series.

\begin{lem}\label{app}
With $A_n=(4n)!/(256^n(n!)^4)$ we have
\[
 \Pi(x,-x)=\sum_{n\ge0} A_n x^{2n}
 = {}_3F_2(1/4,1/2,3/4;1,1;x^2).
\]
\end{lem}
\begin{proof}
The independent variables $u,v$ with the arcsine law can be written as $(1+\cos\theta)/2,(1+\cos\phi)/2$ for independent uniform angles on the circle. In distribution, $u-v=-\sin((\theta+\phi)/2)\sin((\theta-\phi)/2)$. The odd moments vanish. The two half-angles in this product reduced modulo $\pi$ are jointly uniform because the transformation is a surjective homomorphism of tori and preserves normalised Haar measure. Thus the moment of order $2n$ is $\binom{2n}n^2/16^n$. The binomial expansion supplies a further factor $\binom{4n}{2n}/16^n$. Their product is $A_n$.
\end{proof}

The even moments above are the coefficients of the normalised Legendre period in Sun's truncated sums \cite{PG03}. Multiplying these moments of the difference of two arcsine variables by the binomial coefficients of the kernel gives the quartic coefficients. This interpretation determines both the scale and the power of the argument.
\section{The Landen curve in the parameter surface}
For $z=t^2$ write
\[
 x=\frac{4t(1-t^2)}{(1+t^2)^2},\qquad
 V=\frac{4z}{(1+z)^2},\qquad x^2=4V(1-V).
\]
Let $F(z)=2K(z)/\pi={}_2F_1(1/2,1/2;1;z)$ and $B(v)={}_2F_1(1/4,3/4;1;v)$, with Legendre parameter $z$.
\begin{prop}\label{clausen}
As germs at $t=0$,
\[
 \Pi(x,-x)=B(V)^2=(1+z)F(z)^2 .
\]
\end{prop}
\begin{proof}
In Proposition 2.2 and Theorem 3.1 of \cite{alm}, take $\Lambda_1=t$ and $\Lambda_2=(1-t)/(1+t)$. The first coordinate is $4\Lambda_1\Lambda_2/(\Lambda_1+\Lambda_2)^2=x$ and the second is $-(1-\Lambda_1^2)(1-\Lambda_2^2)/(\Lambda_1+\Lambda_2)^2=-x$. The period with value one at the origin is
\[
 (\Lambda_1+\Lambda_2)F(\Lambda_1^2)F(1-\Lambda_2^2).
\]
By Landen's transformation, $F(4t/(1+t)^2)=(1+t)F(t^2)$, giving the expression for the period in terms of the square of $F$. We also have $B(V)=\sqrt{1+z}\,F(z)$. This follows by substitution in the Gauss equations. For $P=z(1-z)$, $L g=(Pg')'-g/4$ and $L_4 f=(v(1-v)f')'-3f/16$ we obtain
\begin{equation}\label{change}
 L\left[\frac{f(V)}{\sqrt{1+z}}\right]
 =\frac{4(1-z)}{(1+z)^{5/2}}(L_4 f)(V).
\end{equation}
The holomorphic solution with constant term one is unique.
\end{proof}
Independently, Clausen's identity applied to $\,{}_2F_1(1/8,3/8;1;x^2)$ identifies the last series in Lemma~\ref{app} with the square of this function. Substitution of $x^2=4V(1-V)$ in its Gauss equation gives the equation for $B(V)$ with the same initial value. This avoids dependence on the choice of chart in the limit where $\Lambda_2=1$. On the real axis the stated equality follows directly for $0\le t<\sqrt2-1$. Continuing past the point where $x=1$ requires tracking the analytic branch.

\section{The three truncations}
Let $p>3$ be prime, let $h=(p-1)/2$ and put
\[
 A(z)=\sum_{n=0}^h\frac{\binom{2n}n^2}{16^n}z^n,\qquad
 B_p(v)=\sum_{n=0}^{p-1}\frac{\binom{4n}{2n}\binom{2n}n}{64^n}v^n,\qquad
 C_p(u)=\sum_{n=0}^{p-1}A_nu^n.
\]
To compare the truncations in the coordinate $z$ we use $U=(1+z)^h B_p(V)$ and
\[
 \mathcal E_p(z)=\frac{(1+z)^{p-1} C_p(4V(1-V))-A(z)^2}{p}.
\]
The positive power of the normalising factor comes from reduction by Frobenius. We work in $\mathbb Z_{(p)}[z,(1+z)^{-1}]$.
\section{The derivative at supersingular parameters}
\begin{thm}\label{main}
The quotient $\mathcal E_p$ is $p$-integral. In the evaluations below we use its reduction and its formal derivative in characteristic $p$. If $A(r)=0$ in $\overline{\Fp}$ and $r\ne-1$, then
\[
 \mathcal E_p(r)=0,\qquad
 \mathcal E_p'(r)=\frac{[r(1-r)]^{p-1}}{(1+r)^p}\ne0.
\]
Thus all these zeros are simple, even those that are not rational over $\Fp$.
\end{thm}

\begin{proof}
Lucas's formula for the coefficients of $F$ and $B$ gives the formal series identities $F\equiv A F^p$ and $B\equiv B_p B^p$ modulo $p$. In both cases the product vanishes if the lowest digit gives a carry in one of the central binomial coefficients. In the absence of a carry the digits separate, and Fermat's little theorem reduces the denominators. Substitution of $B(V)=\sqrt{1+z}F(z)$ gives $U\equiv A$. Define $D=(U-A)/p$.

Theorem 4.1 of Zhi-Hong Sun \cite{sun} applied to the variable $V/64$ gives
\[
 C_p(4V(1-V))\equiv B_p(V)^2\pmod{p^2}.
\]
In particular $\mathcal E_p\equiv2AD\bmod p$. We need to determine $D$ at the roots of $A$.

By the Gauss recurrence, $L A\equiv0$ and $L_4 B_p\equiv0$ modulo $p^2$. In the first case the residual coefficient is $-(h+1/2)^2[z^h]A$. In the second it is $-p^2[v^p]B$, which is integral and divisible by $p^2$. Using \eqref{change} gives $L((1+z)^{-p/2}U)\equiv0\bmod p^2$. With the notation $J=P/(2(1+z))$, Leibniz's rule gives
\[
 L D\equiv 2J A'+J'A\pmod p.
\]
Consequently, over $\Fp(z)$ the function
\[
 \mathcal R=P(AD'-DA')-JA^2
\]
has zero derivative. We claim that $\mathcal R=-J^p$.

To bound the pole at $-1$, observe that the coefficient of index $n$ in $B_p$ has valuation $\lfloor4n/p\rfloor-\lfloor2n/p\rfloor$ by the factorial formula, since $n<p$. Only the terms with $n\le\lfloor3p/4\rfloor$ matter modulo $p^2$. The pole of $D$ therefore has order at most $2\lfloor3p/4\rfloor-h\le p$. Its derivative also has pole order at most $p$ in characteristic $p$.

At infinity $D$ and $A$ grow at most like $z^h$. The leading terms of the Wronskian cancel, so the growth order of $P(AD'-DA')$ is at most $2h=p-1$. The term $-JA^2$ has leading coefficient $1/2$ in degree $p$, since $[z^h]A=1$ in $\Fp$.

Now $\mathcal R\in\Fp(z^p)$ and it vanishes at $0$ and $1$ because of the factors $P,J$. Each zero has order at least $p$, while the only possible poles are at $-1$ and infinity, with order at most $p$. It follows that $\mathcal R=cJ^p$, and the leading term gives $c=-1$.

By Vandermonde's identity, $A(1)=(-1)^h$ modulo $p$, and $A(0)=1$. At every admissible root the preceding identity implies
\[
 P(r) A'(r)D(r)=J(r)^p.
\]
Differentiating $\mathcal E_p\equiv2AD$ and evaluating at the root gives $2J(r)^p/P(r)$, as claimed. This determines the derivative without choosing a lift of $r$.
\end{proof}

\section{Boundary parameters}
Write $\overline{\mathcal E}_p$ for the reduction of the quotient and $q_p(2)=(2^{p-1}-1)/p\bmod p$ for the Fermat quotient.

\begin{prop}\label{borde}
The function $\overline{\mathcal E}_p$ has a pole of order $p-1$ at $-1$. Its leading term at infinity is
\[
 \begin{cases}
 -4q_p(2)z^{p-1}, & q_p(2)\ne0,\\
 \tfrac32 z^{p-2}, & q_p(2)=0.
 \end{cases}
\]
Moreover, $\overline{\mathcal E}_p(0)=0$, $\overline{\mathcal E}_p'(0)=1$ and $\overline{\mathcal E}_p(1)=q_p(2)$. When the last value is zero, its derivative at $1$ is $1/2$.
\end{prop}
\begin{proof}
In this proof, except when computing quotients by $p$, we reduce functions modulo $p$. At $-1$ the last term of $U$ contributing to $D$ has index $n=\lfloor3p/4\rfloor$, and the corresponding coefficient of $B_p$ has valuation one. Earlier terms have poles of strictly lower order. Hence $D$ has a pole of order $p-1$ if $p\equiv1\bmod4$ and of order $p$ if $p\equiv3\bmod4$. Now $A(-1)=[X^h](1-X^2)^h$ in $\Fp$, since the coefficients of $A$ are $\binom hn^2$ in this field. This value vanishes only for odd $h$. Every root of $A$ other than $0,1$ is simple. Indeed, a zero of order $2\le k\le h$ at $r$ would give a nonzero term of degree $k-2$ in the expansion in $z-r$ of $LA$, with factor $P(r)k(k-1)$. Applying $\overline{\mathcal E}_p=2AD$ proves the first assertion.

For the calculation at infinity let $a_h=[z^h]A$ before reduction. With $H_h=\sum_{j=1}^h 1/j$ we have
\[
 \binom{p-1}{h}\equiv(-1)^h(1-pH_h),\qquad
 H_h\equiv-2q_p(2)\pmod p,
\]
where the first congruence is taken modulo $p^2$. The second follows by applying the binomial theorem to $2^p-2$ and dividing by $p$, since $\sum_{j=1}^{p-1}(-1)^{j-1}/j\equiv-H_h$. Thus $a_h=\binom{p-1}{h}^2/16^h\equiv1+2p q_p(2)\pmod{p^2}$. Since $V$ vanishes at infinity, the coefficient of $z^h$ in $D$ is $(1-a_h)/p$. If this coefficient vanishes modulo $p$, write $D=d z^{h-1}+O(z^{h-2})$. Then
\[
 A=z^h+\tfrac14z^{h-1}+O(z^{h-2}),\qquad
 J=-z/2+1+O(z^{-1}).
\]
In $\mathcal R=-J^p$ the coefficient of $z^{p-1}$ gives $d+1/4-1=0$. This proves both leading terms.

Finally $D(0)=0$. For $0\le n\le h$ we have $\binom{2n}n^2/16^n\equiv(-1)^n\binom hn\binom{h+n}n\bmod p^2$ by pairing the factors $2j-1\pm p$. Vandermonde's identity gives $A(1)\equiv(-1)^h\bmod p^2$. Since $V(1)=1$, the original numerator at $1$ is $2^{p-1}-A(1)^2$. If $D$ vanishes at $r=0$ or $1$, differentiating $\mathcal R=-J^p$ there gives $P'(r)A(r)D'(r)=J'(r)A(r)^2$. Hence $\overline{\mathcal E}_p'(r)=1/(1+r)$.
\end{proof}

\section{Consequences and checks}
By Deuring's criterion, the zeros of $A$ are the supersingular parameters of $y^2=x(x-1)(x-r)$. Indeed, $[x^{p-1}](x(x-1)(x-r))^h=(-1)^h A(r)$ in characteristic $p$. If $G_h$ denotes the truncation of $2E(z)/\pi$ through degree $h$, Legendre's differentiation formula gives $G_h(r)=2P(r)A'(r)$. Hence
\[
 G_h(r)D(r)=2J(r)^p .
\]
Changing the Gauss parameter from $1/2$ to $1/4$ gives the same mechanism involving a period of the second kind as in the transformations of a single signature studied in \cite{PG03}. In \cite{PG06} this Wronskian identity is compared with the Franel changes of variable.

\markbox{By Hensel's lemma, each admissible supersingular parameter $r$ has a unique lift to the ring of integers of the corresponding unramified extension at which the two normalised truncations agree exactly. Among the lifts modulo $p^2$ of $r$, all give agreement modulo $p^2$ in the numerator of $\mathcal E_p$ and exactly one gives agreement modulo $p^3$.}

The program \texttt{verificar.py} compares the first 51 even coefficients of the Appell series and verifies the rational identity after clearing denominators for the 44 primes from 5 to 199. Division by the regular factor of $A$ covers 2066 geometric roots in total over these primes. Proposition~\ref{borde} explains why $-1$ is excluded from the count. The preceding proof justifies the calculations at the boundary parameters.

\section{Open questions}
It remains to describe the other zeros of $\overline{\mathcal E}_p$ and their multiplicities. Away from $0,1,-1$ and the roots of $A$, the Wronskian reduces the question of a multiple zero to the two conditions $D(r)=0$ and $A(r)^2=J(r)^{p-1}$. Indeed, there $D'(r)=0$ is equivalent to the second condition whenever the first holds. It would be useful to determine whether their intersection admits a geometric description.

{\small\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935004}{10.5281/zenodo.25935004}. The archive README lists the scripts and gives the commands for reproducing the checks.

}
\end{document}